\documentclass[11pt]{article}
\usepackage[margin=0.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\Z}{\mathbb Z}
\title{Natural boundaries and undecidability for\\ height zeta functions of smooth quartic graphs}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct an effective fixed-dimensional family of smooth quartic hypersurfaces, each isomorphic to affine space over the integers, whose unweighted positive-integer height zeta functions share a leading pole and counting term. A computably enumerable set controls whether a fixed vertical line is a natural boundary or can be crossed meromorphically by a prescribed distance. Meromorphic continuation through a point of the boundary is \(\Sigma^0_2\)-complete, and occurrence of the natural boundary is \(\Pi^0_2\)-complete. The construction uses ordinary Diophantine representability, Pell divisibility and summable weights implemented by exact unweighted counts.
\end{abstract}

\section{Statement}
Fix integers \(A,b\ge1\). Let \(W_e\) be the set of positive integers enumerated by program \(e\) in a fixed standard enumeration. We count all positive integral points and use the maximum of all coordinates as height.
\begin{theorem}\label{main}
There are an integer \(D>A\) and an effective fixed-dimensional family of quartic graphs \(S_e\), each isomorphic to affine space over \(\Z\), with Zariski-dense positive integral points. Writing \(N_e(h)\) for their height-\(h\) counts,
\[
 N_e(h)=h^{D+b}+O(h^D),\qquad
 \sum_{h\le R}N_e(h)=\sum_{h\le R}h^{D+b}+O(R^D),
\]
uniformly in \(e\). Put \(Z_e(s)=\sum_{h\ge1}N_e(h)h^{-s}\) and \(G_e(z)=Z_e(D+z)-\zeta(z-b)\).
Then \(G_e\) is holomorphic for \(\Re z>0\). If \(W_e\) is finite it extends meromorphically to \(\Re z>-A\); if \(W_e\) is infinite it admits no meromorphic continuation through any point of \(\Re z=0\). In this indexed family, crossing even one boundary point and extension to \(\Re z>-A\) are each \(\Sigma^0_2\)-complete, and having the natural boundary is \(\Pi^0_2\)-complete. The crossing result also holds at any specified boundary point.
\end{theorem}
In \(\Re s>D\) the only pole is the simple pole at \(D+b+1\), of residue one. The abstract affine scheme is fixed up to isomorphism; the information concerns the embedding and the height, not a scheme invariant. The smooth quartic graph device is adapted from OpenAI \cite[\S2]{OA}, where it transfers prescribed cuspidal zero data to poles. We instead use ordinary Diophantine representability to encode finiteness and obtain a natural boundary dichotomy. No automorphic input or uniqueness of Diophantine witnesses is used.

\section{Pell divisibility and bounded weighted witnesses}
Let \(\lambda=3+2\sqrt2\) and \(X_n+\sqrt2Y_n=\lambda^n\). These are all positive Pell solutions \(h^2-2y^2=1\), \(n\ge1\): \(\lambda\) is the least positive-coefficient norm-one unit greater than one, and division by an appropriate power of it would otherwise yield a smaller such unit. In that division the two embeddings of the quotient are reciprocal and positive, and the larger is greater than one, so the two integral coefficients are positive. Also
\[
 Y_\ell\mid Y_n\quad\Longleftrightarrow\quad\ell\mid n.
\]
Indeed \(Y_{m+\ell}\equiv X_\ell Y_m\bmod Y_\ell\) and \(\gcd(X_\ell,Y_\ell)=1\); reduce the index modulo \(\ell\) and use \(0\le Y_r<Y_\ell\) for \(0\le r<\ell\).

The set of \((e,q)\) with \(q=Y_\ell\), \(\ell\in W_e\), is computably enumerable, so the Davis--Putnam--Robinson--Matiyasevich theorem \cite{DPR,M} expresses membership using nonnegative integral witnesses. Split an integer polynomial into two nonnegative-coefficient polynomials and introduce a witness for each step of an addition/multiplication circuit. This gives a fixed quadratic system \(F_e(q,z)=0\) in \(d\) nonnegative witnesses \(z\), including a copy \(E=e\), the only equation depending on \(e\). All results here use the usual existence version of this representation; no witness-count bound is required.

Define \(B=1+q+\sum_i z_i\), take an integer \(p\ge d+A+3\), and put
\[
 a_{e,\ell}=\sum_{z:F_e(Y_\ell,z)=0} B^{-p},\qquad
 c_e(n)=\sum_{\ell\mid n}a_{e,\ell}.
\]
Since there are \(O_d(j^d)\) candidate tuples of \(B=j\), \(\sum_\ell a_{e,\ell}\) is uniformly bounded and truncating \(B>h\) costs \(O(h^{d+1-p})\). The coefficient \(a_{e,\ell}\) is positive exactly on \(W_e\). For \(B\le h\) the mean value theorem gives
\[
 0\le B^{-p}-(h^{-A}\lfloor h^A/B\rfloor)^p
 \le p h^{-A}B^{1-p},
\]
and summing costs \(O(h^{-A})\) uniformly.

\section{Exact height counts in a single quartic graph}
We first specify degree-at-most-two residual equations with height coordinate \(h\ge1\). Every nonnegative variable is represented as a positive coordinate minus one; displayed positive variables are unshifted. Use a bit \(\delta\) with \(\delta(\delta-1)=0\) and let
\[
 x=\delta(h-1),\quad q=\delta+q_0,\quad g=\delta+g_0,\quad y=\delta+y_0
\]
with nonnegative \(x,q_0,g_0,y_0,z_i\), the last three expressions being abbreviations. Impose \((1-\delta)v=0\) for each \(v=q_0,g_0,y_0,z_i\), and impose
\[
 (x+\delta)^2-2y^2=\delta,\qquad qg=y,\qquad
 \widetilde F_e(q,z,\delta)=0,
\]
where \(\widetilde F_e\) replaces each constant term in \(F_e\) by its product with \(\delta\), so the parameter-copy residual is \(E-e\delta\). Add \(B+r=h\) with nonnegative \(r\). At \(\delta=0\) this gives a unique baseline assignment with \(B=1\). At \(\delta=1\) it gives \(h=X_n,y=Y_n,q=Y_\ell\) with \(\ell\mid n\) and \(F_e(q,z)=0,B\le h\). Every coordinate is at most \(h\): \(y<h\), \(q,g\le y\), and \(z_i+1\le B\); the shifted bit is at most \(h\) since \(h\ge3\) on the Pell branch.

For each of \(p\) independent copies, count the \(\lfloor h^A/B\rfloor\) choices of \(u\ge1,v\ge0\) with \(Bu+v=h^A\). Represent \(u-1\) and \(v\) by \(A\) base-\(h\) digits \(a_j,s_j\). A digit has a nonnegative complement summing to \(h-1\). With \(c_A=1\) and positive carries \(c_j\) for \(0<j<A\), use the quadratic equations
\[
 B(a_0+1)+s_0=hc_1,\qquad
 Ba_j+s_j+c_j=hc_{j+1}\quad(1\le j<A).
\]
They telescope after multiplication by \(h^j\), and conversely the carries are uniquely read from the low digits. All carries are at least one and at most \(B\): by induction the positive numerator at each step is at most \(h(B+1)-1\). At \(h=1\) the unique digits are zero, \(B=1\), and all carries are one. Thus all coordinates stay below or at \(h\). Add \(b\) nonnegative pairs \(u_i',v_i'\) with \(u_i'+v_i'=(1-\delta)(h-1)\), giving \(h^b\) choices in the baseline and one in the Pell branch.

Add \(P\) positive pairs with sum \(h+1\). Let \(X\) collect all existing positive coordinates, including \(h\) and the added pairs, let \(k=k_0+2P\) be their number, and let \(Q_j(X)\) be all equation residuals. Set \(D=Ap+P\), enlarging \(P\) until \(1+k/3<D-A\). In two further positive coordinates take the graph
\[
 S_e:\quad w=1-\sum_jQ_j(X)^2+
 (t-1)\left(t-\sum_{i=1}^k X_i^3\right).
\]
This is degree exactly four, and forgetting \(w\) identifies it with affine space over \(\Z\). At \(t=1\), positivity of \(w\) is equivalent to all residuals vanishing, then \(w=1\); the height is exactly \(h\). The count from this branch is
\[
 h^{D+b}+
 \mathbf 1_{\{h=X_n,\ n\ge1\}}h^D
 \bigl(c_e(n)+O(h^{-A})\bigr).
\]
For \(t\ge2\), positivity forces \(\sum_i X_i^3\le t\), and hence there are \(O(R^{1+k/3})\) points up to height \(R\). For every fixed positive integral \(X\), all sufficiently large integral \(t\) give positive \(w\), proving Zariski density by evaluating graph-coordinate polynomials first in \(t\), then in \(X\).

As \(X_n\) grows geometrically, \(\sum_{X_n\le R}X_n^D=O(R^D)\). The displayed counts imply both asymptotics in the theorem and, by absolute convergence on dyadic intervals for the \(t\ge2\) branch and geometric summation for the Pell errors,
\[
 G_e(z)=\sum_{n\ge1}c_e(n)X_n^{-z}+E_e(z),
 \qquad E_e\in\mathcal O(\Re z>-A).
\]
The identity extends from the original convergence region.

\section{Boundary poles and recovery}
Put \(L=\log\lambda\). For \(\Re z>0\), absolute convergence gives
\[
 T_e(z)=\sum_{n\ge1}c_e(n)e^{-nLz}
       =\sum_{\ell\ge1}\frac{a_{e,\ell}}{e^{\ell Lz}-1}.
\]
Since \(X_n=\tfrac12\lambda^n(1+\lambda^{-2n})\), expand the binomial factor to obtain, for any integer \(J\ge1\),
\[
 \sum_{n\ge1}c_e(n)X_n^{-z}
 =2^z\sum_{j=0}^{J-1}\binom{-z}{j}T_e(z+2j)+R_{e,J}(z),
 \qquad R_{e,J}\in\mathcal O(\Re z>-2J).
\]
This follows from a locally uniform \(O_J(\lambda^{-2Jn})\) bound on the binomial remainder. For \(W_e\) finite, \(T_e\) is a finite sum of meromorphic functions on the plane. Choose \(2J\ge A\).

For real \(\tau\), dominated convergence gives
\[
 \lim_{\sigma\downarrow0}\sigma T_e(\sigma+i\tau)
 =\frac1L\sum_{\ell:\ell L\tau\in2\pi\Z}\frac{a_{e,\ell}}{\ell}.
\]
Each term is bounded in absolute value by \(a_{e,\ell}/(\ell L)\), using the reverse triangle inequality and \(e^x-1\ge x\). If \(W_e\) is infinite, the limit is positive on the dense set \(\bigcup_{\ell\in W_e}2\pi\Z/(\ell L)\). The expansion with \(J=1\) multiplies the singular limit for \(G_e\) by \(2^{i\tau}\), so none of these limits is zero. Any purported meromorphic continuation near a point of the boundary would have poles at a dense set of points in its domain, which is impossible. This argument makes no assertion that an individual boundary point is an isolated pole in the natural-boundary case.

The radial coefficients also recover the witness weights. With \(\tau_d=2\pi/(dL)\), put
\[
 M_e(d)=L\,2^{-i\tau_d}\lim_{\sigma\downarrow0}\sigma
                     Z_e(D+\sigma+i\tau_d).
\]
Then \(M_e(d)=\sum_{d\mid\ell}a_{e,\ell}/\ell\) and Möbius inversion gives
\[
 a_{e,d}=d\sum_{k\ge1}\mu(k)M_e(dk).
\]
Absolute rearrangement is justified by \(\sum_\ell a_{e,\ell}\tau(\ell)/\ell\le\sum_\ell a_{e,\ell}<\infty\), where \(\tau(\ell)\) counts divisors. This is analytic recovery, not an effective zero test on approximate real data. For instance, if \(W_e\) is the set of primes encoding halting program numbers, \(M_e\) at such a prime is positive exactly when that program halts.

\section{The arithmetical hierarchy}
The finiteness index set \(\mathrm{FIN}=\{e:W_e\text{ finite}\}\) is \(\Sigma^0_2\)-complete. For completeness, membership says that some bound contains all outputs at every stage. For any predicate \(\exists j\,\forall t\,R(x,j,t)\) with \(R\) decidable, at stage \(s\) enumerate the least \(j\le s\) passing all tests \(t\le s\), or \(s+1\) if none passes (add one to make outputs positive). If a witness exists, the outputs eventually stabilize at the least one; otherwise they tend to infinity. This uniform reduction and the analytic dichotomy prove the assertions about complexity in Theorem~\ref{main}.

\begin{theorem}
For a fixed integer \(D\), consider arbitrary finite-variable integral polynomials \(F\), and their height zeta germs counting all positive integral solutions of \(F=0\). Existence of meromorphic continuation along some finite path from the convergence region to a point in \(\Re s<D\) is a \(\Sigma^0_2\) property. The same upper bound holds when the endpoint is a specified computable point of \(\Re s=D\). For the choice of \(D\) in Theorem~\ref{main} these properties are \(\Sigma^0_2\)-complete.
\end{theorem}
\begin{proof}
For \(m\) variables the height counts are computable by finite search and bounded by \(h^m\); the original series is computable on rational complex points in \(\Re s>m+1\), with effective tail bounds. Enumerate finite chains of overlapping open disks with rational centers and radii, the first contained in this half-plane and the last meeting the target half-plane, or containing the specified point as a strict interior point. For the latter condition a finite precision witness is sufficient.

In each disk choose two power series \(P_j,Q_j\) in the rescaled unit-disk variable with real and imaginary parts of all coefficients in \([-M,M]\) for one positive integer \(M\), and \(Q_j(0)=1\). Demand \(P_1=Z_F Q_1\) on the first disk and \(P_jQ_{j+1}=P_{j+1}Q_j\) on the overlaps. It suffices to impose these identities at rational complex points. A solution gives a continuation of the meromorphic germ. Conversely any such path admits a finite chain of local meromorphic representations whose disks are closed inside their local domains. Take rational centers away from poles and denominator zeros, normalize denominators there, and use Cauchy's bound on each rescaled disk for a common \(M\). This remains valid for an endpoint which is a pole, by placing it in the interior of the final disk rather than at its center.

For a fixed chain and \(M\) the coefficients range over a countable product of compact intervals. Failure of any equation, including the normalization, is witnessed on a rational open cylinder, effectively enumerable by truncation, geometric tail bounds and interval arithmetic. Nonexistence of a solution is semidecidable: compactness gives a finite subcover by failure cylinders, and whether a finite list covers the product is decidable by partitioning the finitely many relevant intervals at rational endpoints. Hence existence for fixed chain and \(M\) is \(\Pi^0_1\), giving the claimed upper bound by taking the existential quantifier over those data. For the fixed family in Theorem~\ref{main}, a path from the right half-plane cannot evade a natural boundary; the first boundary crossing would give a forbidden local continuation. The finite case crosses every point. This gives hardness.
\end{proof}

Under a promise of single-valued meromorphic extension in \(\Re s>D\), crossing some boundary point from the right is equivalent to the stated path property; a specified crossing from the right can be encoded with the earlier disks in the right half-plane. No analogous upper bound for extension to the \emph{entire} shifted half-plane is asserted for arbitrary input. The family-specific completeness for that stronger extension property is already in Theorem~\ref{main}.

\noindent AI tools used: ChatGPT
\end{document}